\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.08in,top=1.02in,bottom=1.02in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,booktabs,fancyhdr,xcolor,titlesec}
\definecolor{ink}{HTML}{15374B}
\definecolor{link}{HTML}{025F65}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdfauthor={Rongge Xu},pdftitle={What Survives Condensation?},pdfsubject={Idempotent completion and categories of diagrams}]{hyperref}
\newcommand{\F}{\mathcal F}
\newcommand{\M}{\mathcal M}
\newcommand{\mop}{\mathrm{mop}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\act}{\mathbin{\triangleleft}}
\newcommand{\Vect}{\mathrm{Vect}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\byline}{Rongge Xu}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{11pt plus 3pt minus 2pt}{5pt}
\newcommand{\lead}[1]{\par\addvspace{6pt}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\C}{\mathcal C}\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}\newcommand{\A}{\mathcal A}
\newcommand{\Kar}{\operatorname{Kar}}\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Map}{\operatorname{Map}}\newcommand{\Ps}{\operatorname{Ps}}
\newcommand{\Diag}{\operatorname{Diag}}\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ret}{\mathsf{Ret}}
\newcommand{\Cat}{\mathrm{Cat}}\newcommand{\Mat}{\mathsf{Mat}}
\newcommand{\cx}{\mathbb C}\newcommand{\one}{\mathbf{1}}
\newcommand{\iso}{\xrightarrow{\;\sim\;}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\thispagestyle{empty}\enlargethispage{21pt}\vspace*{-57pt}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\begin{center}
{\fontsize{23}{28}\selectfont\color{ink}\bfseries What Survives Condensation?\par}
\vspace{4pt}{\large\scshape\byline\par}
\end{center}
\begingroup\setlength{\topsep}{3pt}\begin{quotation}\small
\noindent\textsc{Abstract.}\enspace
When is every diagram of retracts a retract of a diagram in the original category? We classify the finite shapes with this property for ordinary and additive categories. For $2$-condensations with pseudonatural transformations the answer changes from essentially discrete shapes in general bicategories to groupoids in complex-linear ones. For idempotent completion of $\infty$-categories we classify all small shapes, detecting an obstruction in the space of equivalences of the shape. For module categories, the obstruction to extending a planar pivot is the failure to trivialize the pivotalized relative Serre functors.
\end{quotation}\endgroup

\section{The question}
For a complex fusion category $\F$, let $\Mod(\F)$ denote the bicategory of finite semisimple right $\F$-module categories. Each is a $2$-condensate of the regular module \cite[Prop.~1.3.13]{DR}, \cite[Rem.~2.1.8]{Dec}. Is every module functor a condensate of an endofunctor of that generator? With invertible naturality squares this fails already for $\F=\Vect$, the category of finite-dimensional vector spaces, and the functor $\Vect\to\Vect^2$, $V\mapsto(V,0)$. Yet in an ordinary Karoubi envelope every arrow is a retract of an old arrow.

Our motivation comes from Quan Chen's example \cite[Cor.~3.1]{Chen} of a spherical prefusion $2$-category whose semisimple completion admits no planar pivotal structure. The completed $2$-category still has adjoints. \emph{What determines whether a structure survives condensation completion?}

\emph{Generating objects is not the same as generating their relations.} To define an operation on generators and check its laws there, one wants splittings of its inputs that respect every required naturality square. For diagrams of shape $J$, the question is whether completion commutes with forming diagrams, as measured by
\begin{equation}\label{comparison}
 K\Diag(J,\C)\longrightarrow \Diag(J,K\C).
\end{equation}
For Karoubi completion $K=\Kar$ use $\Diag=\Fun$. For $2$-condensation completion $K=K_2$ use $\Diag=\Ps$ (pseudofunctors, pseudonatural transformations and modifications).

\begin{theorem}\label{finite}
For finite ordinary $J$, the comparison \eqref{comparison} is an equivalence for every ambient category in a given row exactly when $J$ meets the condition in that row.
\end{theorem}
\begingroup\setlength{\topsep}{3pt}\begin{center}\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular*}{.96\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Ambient category & Completion & Condition on a skeleton of $J$\\
\midrule
Ordinary category & $\Kar$ & $vu=1$ implies $u=v=1$\\
Additive category & $\Kar$ & All finite shapes\\
Bicategory & $K_2$ & Discrete\\
Complex-linear bicategory & $K_2$ & Groupoid\\
\bottomrule
\end{tabular*}
\end{center}
\noindent\small
Finite means finitely many objects and arrows. We allow all ordinary diagrams in the additive case. Bicategories have idempotent-complete homs, and equivalence means biequivalence. Linear homs are additive and $\cx$-linear with bilinear composition. We take no separate completion under sums of objects.\par\endgroup

\lead{Theorem~\ref{higher} (\S7)}
For a small $\infty$-category $J$, $\Kar\Fun(J,\C)\to\Fun(J,\Kar\C)$ is an equivalence for every small $\infty$-category $\C$ exactly when every split monomorphism in $hJ$ is invertible and the core $J^\simeq$ is $0$-truncated. The homotopy category $hJ$ records only the components of each automorphism space, so it misses higher homotopy at the identity.

The two uniform classifications are our main results. The key steps are a single obstruction for every finite nongroupoid in both bicategorical cases and the necessity of the condition on the entire core in Theorem~\ref{higher}. The input-density principle connects these classifications to the survival of categorical structures. In \S6 we apply it to equivariant module categories and identify the obstruction to planar pivotality through relative Serre duality.

\clearpage
\section{Which inputs determine an operation?}
An operation $a\colon A(\C)\to\C$ may take tuples, arrows or entire diagrams as inputs. If $i=i_\C\colon\C\to K\C$ is the unit of a reflective localization, we want to extend $ia$ along $A(i)\colon A(\C)\to A(K\C)$. Call $\D$ \emph{local} if $i_\D$ is an equivalence and a map \emph{dense for $K$} if $K$ inverts it.

\lead{Input density principle}
The map $A(i)$ is dense for $K$ if and only if, for every local $\D$, restriction is an equivalence
\begin{equation}\label{restriction}
 \Map(A(K\C),\D)\longrightarrow \Map(A(\C),\D).
\end{equation}
Since $\D$ is local we may apply $K$ to both sources, and the claim follows by Yoneda. For an ordinary reflection use hom sets. For $\Kar$ and $K_2$ the universal properties include transformations, so we may use functor categories and pseudofunctor bicategories, respectively.

Density suffices to extend $a$ (take $\D=K\C$). A particular operation may extend without it. The inclusion $\C^\simeq\to\C$ of the core always extends, yet $\C^\simeq\to(\Kar\C)^\simeq$ can miss components and both groupoids are already idempotent complete.

An endofunctor $A$ preserves maps inverted by $K$ exactly when every $A(i_\C)$ is dense. Apply $KA$ to $i_\D w=K(w)i_\C$ and use two out of three. Thus such input functors compose.

For $A=\Diag(J,-)$, $KA(i)$ is \eqref{comparison} once $A(K\C)$ is complete. Density then asks whether every new diagram comes from splitting an old one.

\lead{Coherence}
To retain the comparison on old inputs, consider pairs of operations $a,b$ with a specified equivalence $ia\simeq bA(i)$. These squares form the homotopy pullback
\begin{equation}\label{relative}
 \Map(A(\C),\C)
 \mathop{\times}^{h}_{\Map(A(\C),K\C)}
 \Map(A(K\C),K\C).
\end{equation}
By \eqref{restriction}, density makes projection to $a$ an equivalence. In an $\infty$-category with finite products, \eqref{relative} for $n$-tuples is the mapping space from $i^n$ to $i$ in the arrow category. Source evaluation respects substitution by pasting. Density in each arity thus gives an equivalence $\End(i)\to\End(\C)$ of operads. Take derived maps from a fixed operad (cf.~\cite[(1.2), Lemma 3.2]{CGMV} for the strict case).

For structures computed by homotopy limits, assume projection respects substitutions and boundaries. Density at each input gives an objectwise equivalence, hence contractible fibres over old structures.

Mapping spaces omit noninvertible cells. Use the universal property with transformations and modifications, keeping the comparison in \eqref{relative} invertible. Full faithfulness lifts cells with fixed boundaries and reflects equations. Prescribing new components is extra (\S6).

\lead{Tensor products and duals}
Finite tuples split componentwise. A tensor product therefore extends, as do its unit constraints on single objects, its associator on triples and any braiding on pairs. Full faithfulness on quadruples reflects the pentagon, and on triples the hexagons. A biadditive tensor extends additively in each variable.

For an ordinary rigid monoidal category $\C$, the tensor of $(X,e)$ and $(Y,d)$ in $\Kar\C$ is cut out by $e\otimes d$. A left dual of $(X,e)$ is $(X^\vee,e^\vee)$, using the transpose idempotent. Restrict the evaluation and coevaluation to these summands. The identity
$\mathrm{ev}(e^\vee\otimes 1)=\mathrm{ev}(1\otimes e)$ and its coevaluation analogue reduce the triangles to $e$ and $e^\vee$, the new identities. Right duals work likewise.

Even a given pivotal isomorphism $p\colon\id\iso(-)^{\vee\vee}$ restricts, since $p_Xe=e^{\vee\vee}p_X$ and monoidality restricts on pairs. In \S6 the same use of mates gives adjoints in a bicategory, where a pivotal comparison has an extra constraint on its components.

\clearpage

\section{Splitting a diagram}
In $\Kar\C$ an object is a pair $(X,e)$ with $e^2=e$, and a map to $(Y,d)$ is an arrow $f$ with $f=dfe$. Call the objects $(X,1)$ and their isomorphic copies \emph{old}. The inclusion $\Fun(J,\C)\to\Fun(J,\Kar\C)$ is fully faithful, and the target is idempotent complete. Indeed, split an idempotent transformation at each vertex and restrict the arrows to the images. Naturality makes these restrictions functorial. Maps between the resulting diagrams are precisely the maps fixed on both sides by the projectors. Thus \eqref{comparison} is fully faithful, and its essential image consists of retracts of old diagrams.

This reduction, the arrow case, the walking-retraction counterexample and free adjunction of identities are due to B\"ohm, Lack and Street \cite[\S\S1.1--1.2, Examples 1.1--1.2]{BLS}. See also Ramzi \cite{Ramzi} for finitely cocomplete $\infty$-categories. We use the fresh-identity construction to prove necessity in the first row. We work on a skeleton, since equivalences of shapes preserve both sides of \eqref{comparison}.

\lead{Why the middle object matters}
For $F\colon J\to K\C$, choose splittings through old objects $X_i$ with legs $X_i\xrightarrow{q_i} F_i\xrightarrow{r_i} X_i$. For $i\xrightarrow{u}j\xrightarrow{v}k$ put $\widetilde u=r_jF(u)q_i$. Then
\begin{equation}\label{middle}
 \widetilde v\,\widetilde u
   =r_kF(v)\,\underbrace{(q_jr_j)}_{\text{middle factor}}\,F(u)q_i,
 \qquad
 \widetilde{vu}=r_k F(vu) q_i .
\end{equation}
For ordinary retractions $q_jr_j=1$. Composition works, but $\widetilde{1_i}=r_iq_i$ can differ from $1_{X_i}$. In a $2$-condensation even the middle factor need only \emph{contain} the identity as a retract.

\lead{Ordinary categories}
Suppose identities on the skeleton are indecomposable as in the first row \cite[Exercise~3.3.1.2]{Ker}, \cite[\S5]{GKT}. Use $\widetilde u$ on nonidentities and $1_{X_i}$ on identities. Nonidentities compose to nonidentities, so \eqref{middle} gives an old functor $G$. The equations $q_jG(u)=F(u)q_i$ and $G(u)r_i=r_jF(u)$ give the diagram retraction.

Conversely, adjoin a fresh identity to each object of $J$, retaining the original multiplication. In the resulting category $\C$ the original arrows form a two-sided ideal, and the original identities $e_i$ give a fully faithful $F\colon J\to\Kar\C$, $i\mapsto(i,e_i)$. If $vu=1$, any $G\colon J\to\C$ sends both factors to fresh identities. If $F$ retracts from $G$, then $F(u)$ is invertible, with inverse $q_i G(u)^{-1}r_j$. Thus $u$ is invertible, so $i=j$ by skeletality. Now $F(u)=q_i r_i=1$, forcing $u=v=1$. No finiteness was used. Henry's analogous test on the identity diagram for $\operatorname{Ind}_\kappa$ rules out all nonidentity endomorphisms \cite[Thm.~1.3, Prop.~3.4]{Henry}.

\lead{Additive categories}
We seek a diagram $L$ with each $F_j\oplus L_j$ old. For finite $J$ put
\[
 E_j=\bigoplus_{u:i\to j}X_i,\qquad
 p_j\colon E_j\to F_j,\qquad p_j|_u=F(u)q_i .
\]
Postcomposition on labels makes $p\colon E\to F$ natural. At $1_j$, $r_j$ gives a section $t_j$ of $p_j$.

Split $1-t_jp_j$ in $\Kar\C$. Its image $\ell_j\colon L_j\to E_j$ is a kernel of $p_j$, since this projector fixes precisely the maps into $E_j$ killed by $p_j$. By naturality of $p$, each $E(u)$ restricts to a map $L_i\to L_j$. Uniqueness makes these restrictions functorial.

Transport $F\oplus L$ along the objectwise isomorphisms $(t_j,\ell_j)\colon F_j\oplus L_j\iso E_j$. By fullness this gives a $\C$-valued diagram with $F$ as a retract. The sums enlarge the \emph{objects} and transport supplies new arrows. No natural splitting of the original $p$ is required.

For the trivial line on $BC_2$ over $\mathbb F_2$ with $q=1$, the regular augmentation $p$ kills all invariant vectors, so it has no natural section. For finite groups compare equivariantization with trivial action \cite[Lemma 2.16]{Sun}, \cite[Lemma A.14]{HO} under their respective hypotheses. Here no division is needed. See also the remark on linear completion and finite $2$-limits in \cite[Rem.~2.4]{Pog}.

\clearpage

\section{Condensation in a bicategory}
In a bicategory the legs of a $2$-condensation $X\to Y$ carry $2$-cells
\begin{equation}\label{split}
 q\colon X\to Y,\quad r\colon Y\to X,\qquad
 \one_Y\xrightarrow{\eta}qr\xrightarrow{\epsilon}\one_Y,\qquad
 \epsilon\eta=1.
\end{equation}
We suppress coherence isomorphisms. In \eqref{middle}, inserting $q_jr_j$ and then removing it gives the identity. The reverse composite is $\eta_j\epsilon_j$. In the linear case, splitting $1-\eta_j\epsilon_j$ gives $q_jr_j\simeq\one_{F_j}\oplus D_j$. Thus the product of the lifts can have an extra summand $r_kF(v)D_jF(u)q_i$ depending on the factorization. A relation identifying two composites need not identify what remains at their intermediate vertices.

\lead{Completion}
A $2$-condensation monad is an endomorphism $e$ with associative multiplication $\mu$ and coassociative comultiplication $\delta$ satisfying
\[
 (\mu e)(e\delta)=\delta\mu=(e\mu)(\delta e),\qquad \mu\delta=1_e .
\]
A splitting identifies these data with $(rq,r\epsilon q,r\eta q)$ from \eqref{split}. Interchange gives the first identities and $\epsilon\eta=1$ gives the last. No adjunction of the legs is required.

We use Gaiotto and Johnson-Freyd's completion \cite[Thm.~2.3.11]{GJF}, \cite[Prop.~1.2.3, Lemma A.2.4]{Dec}, \cite[Thm.~3.10]{Kam}. It preserves products, embeds by equivalences on homs and splits all such monads, universally for pseudofunctors, pseudonaturals and modifications into complete targets. An inclusion inducing equivalences on homs becomes a biequivalence under $K_2$ exactly when each object is a $2$-condensate of an old one. This applies to $\B\to K_2\B$. In the linear case bimodule sums and blockwise balancing idempotents preserve local additivity and bilinearity.

\begin{lemma}\label{target}
If $\D$ is $2$-condensation complete, so is $\Ps(J,\D)$.
\end{lemma}
\begin{proof}
Idempotent modifications split pointwise by local idempotent completeness alone. The modification equation intertwines the idempotents on the two sides of each naturality square. Restrict the square and its inverse to their images. They remain inverse, and the unit and composition laws restrict with them \cite[Lemma A.11]{Kam}.

Set $\A=\Ps(J,\D)$. Evaluation gives a pseudofunctor $J\to\Ps(\A,\D)$. Since $\A$ is locally idempotent complete, we may lift this diagram along the biequivalence
\[
 \Ps(K_2\A,\D)\longrightarrow\Ps(\A,\D)
\]
by composing with a pseudoinverse. Exchange the two variables of the lift. This gives $P\colon K_2\A\to\Ps(J,\D)$ whose restriction to $\A$ is equivalent to the identity.

Explicitly, for $H\colon J\to\Ps(\B,\D)$ the exchanged diagram sends $b$ to $j\mapsto H(j)(b)$. Its square for $f\colon b\to b'$ and $u\colon i\to j$ is the inverse of the square of $H(u)$ at $f$. The two composition laws are pseudonaturality in $f$ and the modification axiom for the compositor in $u$, with the unit laws obtained likewise. The same exchange on comparison squares carries the equivalence over $\A$ to the stated equivalence. Now split a condensation monad of $\A$ in $K_2\A$ and apply $P$. Transport back along the equivalence at the carrier, composing one leg with that equivalence and the other with its inverse. The naturality square at the monad identifies the resulting endomorphism with the given one, compatibly with $\mu,\delta$ by naturality in $2$-cells.
\end{proof}

Compare the pointwise argument for Karoubi-complete linear enrichment \cite[proof of Lemma 2.24, (2.20)]{Class} and the $C^*$-categorical result for Q-systems \cite[Thm.~1.1]{Ghosh}. The homs between old diagrams are unchanged. By Lemma~\ref{target} it remains to decide whether each new diagram is a $2$-condensate of an old one with invertible naturality squares on both legs.

\clearpage

\section{The obstruction in a naturality square}
The same middle factor occurs at the end of a single arrow. For the proposed lift in \eqref{middle},
\[
 q_j\widetilde u=(q_jr_j)F(u)q_i,\qquad
 \text{and pseudonaturality would require}\quad q_j\widetilde u\simeq F(u)q_i .
\]
The splitting gives a retract. To exclude all possible lifts we use the fact that isomorphic matrices have the same support.

\lead{Every nongroupoid fails}
Use the Kapranov--Voevodsky matrix model \cite[pp.~1--2]{Elg}. In $\Mat$ the objects are finite sets. Arrows $S\to T$ are $T\times S$ matrices in $\Vect$ and $2$-cells are entrywise maps. Composition uses $\oplus,\otimes$. Evaluating on coordinate lines identifies module functors $\Vect^S\to\Vect^T$ and their transformations with these matrices and maps.

Take the full subbicategory on a singleton as old. A column and row of copies of $\cx$ exhibit every set as its condensate by splitting off the diagonal. Thus both bicategories have equivalent completions. Homs in $K_2\Mat$ between these objects remain matrix categories.

In a nongroupoid some $u\colon i\to j$ has no right inverse (otherwise each right inverse itself has one). Put $S_k=\{*\}\amalg J(j,k)$ with postcomposition fixing $*$. Graph matrices give $F\colon J\to\Mat$, with $\cx$ at each input's image and zero elsewhere. Compositors identify the unique contributing path in each nonzero entry, so the pentagon follows from the tensor unit constraints.

If an old $G$ condenses onto $F$ via $Q,R$, every entry of the column $Q_k$ is nonzero since $\one_{S_k}$ retracts from $Q_kR_k$. Pseudonaturality requires
\begin{equation}\label{support}
 F(u)Q_i\simeq Q_jG(u).
\end{equation}
The left side vanishes at $1_j$ since $uw\ne1_j$ for all $w$, but is nonzero at $*$. The right side tensors every entry with $G(u)$, so all vanish or none do. This rules out \emph{every} lift. The representable enforces the relations of $J$ while keeping the missing row of the introductory example $\binom{\cx}{0}$.

\lead{Unrestricted bicategories}
Discrete families condense componentwise. In locally discrete bicategories the monad and splitting equations reduce to idempotents and retractions. Thus the first row also excludes groupoids with nontrivial automorphisms, proving the third row.

\lead{Linear bicategories}
Reduce a finite groupoid to groups. For a weak action $\rho$ of $H$ on $Y$, choose \eqref{split} with $X$ old and give $X$ the trivial action. Apply ordinary induction in the two hom categories \cite[Rem.~2.7, Lemma 2.14]{Sun}, setting
\[
 Q=\bigoplus_{g\in H}\rho_g q,\qquad
 R=\bigoplus_{g\in H}r\rho_{g^{-1}}.
\]
Write $c_{h,g}\colon\rho_h\rho_g\iso\rho_{hg}$ for the compositors. On the $g$-summands of $\rho_h Q\iso Q$ and $R\rho_{h^{-1}}\iso R$ use $c_{h,g}q$ and $r c_{g^{-1},h^{-1}}$, respectively. Both land at $hg$. The pentagon gives coherence. Under conjugation by $h$, the $(g,k)$ entry of $QR$ goes to $(hg,hk)$. Write $\sigma_g\colon\one_Y\iso\rho_g\rho_{g^{-1}}$ for the unit comparison followed by $c_{g,g^{-1}}^{-1}$. Use on the diagonal
\[
 (\rho_g\eta\rho_{g^{-1}})\sigma_g,\qquad
 |H|^{-1}\sigma_g^{-1}(\rho_g\epsilon\rho_{g^{-1}})
\]
as section and projection components, zero elsewhere. They are equivariant because
\[
 (c_{h,g}*c_{g^{-1},h^{-1}})(\rho_h\sigma_g\rho_{h^{-1}})\sigma_h=\sigma_{hg},
\]
by the pentagon on $h,g,g^{-1},h^{-1}$ and the unit laws. The composite is $|H|^{-1}\sum_g 1=1$. This proves the fourth row. Here we sum \emph{arrows} and average a splitting. Neither operation can supply the missing row in \eqref{support}.\hfill$\square$

\clearpage
\section{What the Obstruction Depends On}
\lead{The regular module with symmetry}
For a finite group $H$ and a complex fusion category $\F$ there is a biequivalence
\[
 \Mod\bigl(\Fun(BH,\F)\bigr)\simeq\Ps\bigl(BH,\Mod(\F)\bigr).
\]
Here $\Mod$ uses finite semisimple right modules. With pointwise tensor, $\Fun(BH,\F)$ is a fusion category. The representations of $H$ on multiplicity spaces are semisimple, the unit is simple and duals carry contragredient actions.

The right side is $2$-condensation complete by \cite[Thm.~2.1.7]{Dec} and Lemma~\ref{target}. The proof in \S5 gives a single generator, the regular module with trivial action. Evaluation at the tensor unit identifies its equivariant endofunctors with $\Fun(BH,\F)$. Such a functor acts by left tensoring with its value there. Its squares give an $H$-action on that value and modifications are intertwiners. Composition corresponds to pointwise tensor. Thus both sides complete the same one-object bicategory \cite[Rem.~2.1.8]{Dec}. For $\F=\Vect$ this recovers D\'ecoppet's $2\mathrm{Rep}(H)\simeq\Mod(\mathrm{Rep}(H))$ \cite[Ex.~1.3.7, Lemma 1.3.8]{Mor}.

\lead{One arrow with lax squares}
For $f\colon Y_0\to Y_1$ take \eqref{split} at both ends, $T_i=q_ir_i$. If we drop invertibility in \eqref{support}, the old arrow $g=r_1 f q_0$ admits lax squares
\[
 f q_0\xrightarrow{\eta_1 f q_0}q_1g,\qquad
 g r_0\xrightarrow{r_1 f\epsilon_0} r_1 f .
\]
Their composite $a=(T_1 f\epsilon_0)(\eta_1 f T_0)$ satisfies
$a(f\eta_0)=\eta_1 f$ and $(\epsilon_1 f)a=f\epsilon_0$ by interchange. These modification equations give a condensation of arrows. Idempotent modifications still split by restriction to images, and homs between old arrows are unchanged. This proves $K_2$-density for lax squares. Completeness of the lax arrow bicategory is a separate question, since Lemma~\ref{target} inverts the mixed squares.

\lead{Adjoints and planar pivotality}
If $\B$ has idempotent-complete homs and every $1$-cell has left and right adjoints, so does $K_2\B$ \cite[Thm.~4.1.2]{GJF}. The proof exhibits a new arrow as a retract of one with adjoints. Splitting the mates of its projector gives adjoints for the retract, as in \S2. The legs in \eqref{split} need not themselves form an adjunction.

Choose compatible double right adjoint pseudofunctors $D(f)=f^{RR}$ on $\B$ and $K_2\B$, fixing objects. Consider the planar datum of a pseudonatural equivalence $P_0\colon\id\Rightarrow D$ on $\B$ with identity components and squares $p_f\colon f\iso D(f)$. Universality gives a pseudonatural equivalence $N\colon\id\Rightarrow D$ and an invertible modification $\lambda\colon N|_\B\Rightarrow P_0$ (compare \cite[Lemma~3.25]{CL}). The component at a new object $X$ is an autoequivalence $N_X$ of $X$.

An extension with identity components exists exactly when we can choose \mbox{$t_X\colon N_X\iso\one_X$} extending $\lambda$. For $f\colon X\to Y$, replace the square $n_f\colon N_Y f\iso D(f)N_X$ by
\[
 p^t_f=(D(f)t_X)\,n_f\,(t_Y^{-1} f).
\]
Naturality persists and the two cells at the middle object cancel in composites. Conversely, full faithfulness on modifications lifts $\lambda$ to an invertible modification from $N$ to any such extension, giving the $t_X$. Changing components on the old objects alone by $\lambda$ lets us assume $N|_\B=P_0$ and $\lambda=1$ from now on.

The obstruction can occur at a single object. Restricted to $\End(X)$, the formula needs only $t_X$ and gives a pivot, since composition here is the tensor product.

\clearpage
\lead{The component at a module}
Return to $\Mod(\F)$, generated by the regular right module $\F$. Write $L_a=a\otimes-$ and choose the dual $a^r$ with evaluation $a\otimes a^r\to\one$, so $L_a^R\simeq L_{a^r}$. Let $p_a\colon a\iso a^{rr}$ be a pivot, with $P_0$ given by $L_{p_a}$. For $m\in\M$ put $T_m\colon\F\to\M$, $T_m(a)=m\act a$. Since $N_\F=\id_\F$, evaluating $n_{T_m}$ at the tensor unit gives, naturally in $m$,
\[
 N_\M(m)\simeq T_m^{RR}(\one)=S_\M(m).
\]
Indeed $T_m^R=[m,-]$ is internal Hom. Taking right adjoints in $T_m^R T_n\simeq L_{[m,n]}$ and evaluating at $\one$ gives $[n,S_\M(m)]\simeq[m,n]^r$. Thus $S_\M$ is the right relative Serre functor for $\M$ viewed as a left module over $\F^{\mop}$, with reversed tensor \cite[(2.30), Rem.~2.10]{FGJS}. Since $n_{L_a}=L_{p_a}$, the composition law at $T_{m\act a}\simeq T_m L_a$ identifies the module constraint with
\[
 S_\M(m\act a)\simeq S_\M(m)\act a^{rr}
 \xrightarrow{\,1\act p_a^{-1}\,}S_\M(m)\act a .
\]
Thus $N_\M\simeq S_\M^p$ as module functors, and $t_\M^{-1}$ is a module pivot $\id_\M\iso S_\M^p$ \cite[Def.~5.1]{FGJS}.

\lead{Chen's example}
Chen \cite[\S3, Cor.~3.1]{Chen} takes a nonpivotal fusion category $\C$ whose Drinfeld centre has a spherical pivot \cite[Thm.~2.1]{LWZ}. Under the linear biequivalence $\Mod(Z(\C))\simeq\mathrm{Bim}(\C)$ \cite[Ex.~5.3.7]{Mor}, let $\M$ correspond to the free bimodule $\C\boxtimes\C$ with its outer actions. Chen's endomorphism argument translates into $N_\M\not\simeq\one_\M$. Indeed, evaluation at $\one\boxtimes\one$ gives
\[
 \End(\M)\simeq\C^{\mop}\boxtimes\C,\qquad
 F_{u,v}(x\boxtimes y)=(x\otimes u)\boxtimes(v\otimes y).
\]
A trivialization would give a pivot on $\End(\M)$. It would restrict to $\C$ along the fully faithful tensor functor $v\mapsto F_{\one,v}$, which preserves duals up to canonical comparison.

For simple $m,n\in\M$, take unit multiplicities in $[n,S_\M(m)]\simeq[m,n]^r$. Duality permutes simples and fixes $\one$, so $\dim\operatorname{Hom}(n,S_\M^p(m))=\dim\operatorname{Hom}(m,n)$. Thus $S_\M^p$ fixes each simple up to isomorphism. By finite semisimplicity over $\cx$, isomorphisms on simple representatives extend to a natural isomorphism $S_\M^p\simeq\id_\M$ of linear functors. No such isomorphism respects the $Z(\C)$-action.

\lead{Tensor products}
Suppose $K_2\B$ is monoidal, $\B$ is closed under $\otimes$ and $P_0$ respects tensor products of arrows via the canonical adjoint comparisons.

The comparisons $\otimes\Rightarrow D\circ\otimes$ with components $N_{X\otimes Y}$ and $N_X\otimes N_Y$ agree on old pairs, identifying $\one_X\otimes\one_Y\simeq\one_{X\otimes Y}$. Density on pairs extends the identity uniquely to an invertible modification $m$. The squares $p^t$ respect binary tensor products exactly when
\[
 t_{X\otimes Y}=(t_X\otimes t_Y)m_{X,Y},\qquad
 m_{X,Y}\colon N_{X\otimes Y}\iso N_X\otimes N_Y.
\]
If $p^t$ respects tensors, both sides of the equation for $t$ are modifications to the same comparison, equal on old pairs, hence everywhere. Conversely substitution gives the tensor law. Normalization on equivalences is a separate condition. Full Douglas--Reutter pivotality also requires object duals and the surface ribbon axiom \cite[Def.~2.2.4]{DR}.

\lead{Scalar sphericality}
Suppose the \emph{full} Douglas--Reutter pivotal structure has extended, with $\End(\one_I)=\cx$ at the tensor unit $I$. For $f\colon X\to Y$ with planar traces $\ell_f,r_f$, both sphere evaluations $b_X\colon\End(\one_X)\to\cx$, front and back, satisfy $b_Yr_f=b_X\ell_f$ \cite[Prop.~2.2.9, \S2.3]{DR}, \cite[(1)]{Chen}.

If $\one_Y$ retracts from $fg$, factor any $\beta\in\End(\one_Y)$ through $fg$. Taking mates under $f^*\dashv f\dashv f^*$ gives $f^*\xrightarrow{u}g\xrightarrow{v}f^*$ and
\[
 \beta=\epsilon_f(fvu)\eta_{f^*}=\epsilon_f(\alpha f^*)\eta_{f^*}=r_f(\alpha),
\]
where $\alpha$ is the mate of $vu$. Thus $r_f$ is onto and equality on old objects passes to all condensates. Over $\cx$, Chen proves sphericality for every pivotal prefusion $2$-category \cite[Thm.~B]{Chen}.

\clearpage

\section{Higher homotopies at the identity}
Return to ordinary retracts in $\infty$-categories, where $\Kar$ splits coherent idempotents.

\begin{theorem}\label{higher}
For a small $\infty$-category $J$, the canonical functor
\[
 \Kar\Fun(J,\C)\longrightarrow\Fun(J,\Kar\C)
\]
is an equivalence for every small $\infty$-category $\C$ if and only if every split monomorphism in $hJ$ is invertible and $J^\simeq$ is $0$-truncated.
\end{theorem}

The first condition excludes proper retracts in $hJ$. The walking retraction $\Ret$, freely generated by $0\xrightarrow{s}{+}\xrightarrow{r}0$ with $rs=1_0$, fails only this test. We have $sr\ne 1_+$, and the only isomorphisms are identities.

The core $J^\simeq$ is the space of objects and equivalences. To say it is $0$-truncated means that each connected component is contractible. Equivalently, each object has a contractible space of self-equivalences. This rules out nontrivial automorphisms in $hJ$ as well as nontrivial higher homotopies among equivalences.

To see what $hJ$ misses, think of $J=K(\mathbb Z,2)$ as a $2$-groupoid with one object $x$ and one $1$-cell $\one_x$. Its $2$-automorphisms are the integers, with both compositions given by addition. The homotopy category sees only $x$ and its identity. Yet distinct integers give nonhomotopic loops at $\one_x$ in the space of self-equivalences. Thus only the second test fails.

For ordinary $J$ we recover the first row. In a Segal presentation with discrete objects, one per equivalence class, the two conditions express splitness \cite[\S5]{GKT}. The identity components are contractible and their complement is closed under composition.

\lead{One diagram suffices}
For finite posets apply the $\operatorname{Ind}$ comparison to $\C\to\Kar\C$. Since $\operatorname{Ind}$ inverts this map, taking compact objects gives the result \cite[5.3.5.15, 5.4.2.4]{HTT}. In general the target is idempotent complete, so we need precisely generation by retracts \cite[8.5.4.14, 8.5.5.3, 8.5.6.11]{Ker}.

Choose a discrete set $S$ of representatives for $\pi_0(J^\simeq)$. At each $x\in S$ attach a copy of $\Ret$ along $0$, identifying $\Ret$ with its nerve. Write
\[
 L=J\amalg_S\coprod_{x\in S}\Ret_x\quad\text{in }\Cat_\infty,\qquad
 j\colon J\to L,\qquad p\colon L\to J
\]
for the pushout, inclusion and collapse. Let $\A\subset L$ be full on the added objects $x^+$. Together with $J$ these exhaust $L$ up to equivalence since the cocone factors through their full subcategory. Product with a test category preserves colimits, so
\[
 \Fun(L,\D)\simeq\Fun(J,\D)\times_{\D^S}\prod_{x\in S}\Fun(\Ret_x,\D).
\]
In particular $jp\to\id_L\to jp$ is a natural retraction. Glue the identities on $J$ to $\mathrm{const}_0\to\id\to\mathrm{const}_0$ on each copy, including the composite identity.

It suffices that $j$ retract from an $\A$-valued diagram. Given $F\colon J\to\Kar\C$, choose a retraction of each $F(x)$ from an old object. The triangles extend coherently to $\Ret_x$ \cite[8.5.1.31]{Ker}, so the pullback extends $F$ to $L$ with $\A$ sent to old objects. Apply this extension to the retraction of $j$. Conversely $\Kar\A\simeq\Kar L$ by the attached retractions. Test the comparison at $\C=\A$ on $j$ in this completion. Its diagram retraction lives in $L$ by full faithfulness of $L\to\Kar L$.

\clearpage
\lead{Mapping spaces}
Since $S\to\coprod_x\Ret_x$ is fully faithful, the pushout formula of Haine, Ramzi and Steinebrunner \cite[Thm.~0.1]{HRS} and Sattler \cite[Cor.~6]{Sat} specializes to
\begin{equation}\label{mapping}
 \Map_L(a,b)\simeq\Map_J(pa,pb)\amalg
 \begin{cases}
 \{1_{x^+}\}&a=b=x^+,\\
 \varnothing&\text{otherwise}.
 \end{cases}
\end{equation}
The first summand sends $f$ to $s_b j(f)r_a$, with $s_a,r_a$ the attached legs at $a=x^+$ and identities for $a\in J$. Here is the presheaf calculation. Opposites preserve the pushout, so presheaves glue by the same pullback. Extend $h_y$ for $y\in J$ constantly over each copy. There $0$ is terminal, so a constant presheaf is $V\times h_0$. Maps out are determined at $0$, hence the extension represents evaluation at $y$.

For $x^+$ replace the $x$-piece of the extension of $h_x$ by $\mathrm{const}\,V\amalg_{h_0}h_+$ with $V=\Map_J(x,x)$, using $1_x$ and $s$. The value at $0$ is unchanged. At $+$ the map $h_0(+)\to h_+(+)$ selects $sr$ in $\{sr,1_+\}$, leaving one isolated point. By Yoneda the space of maps from the glued presheaf to $P$ is $P(x)\times^h_{P(x)}P(x^+)\simeq P(x^+)$, with maps the identity and restriction along $s$. The extra point is the universal element. The inclusion of the extension of $h_x$ is induced by $s_x$, and constant extension in the source precomposes by $r_a$, giving \eqref{mapping}.

\lead{Necessity}
By $r_as_a=1$, the first summands in \eqref{mapping} form an ideal on passage to $h\A$. Only fresh identities can occur in a split pair, and $\A^\simeq$ is discrete. If $j$ retracts from $G\colon J\to\A$, then $\id_J$ retracts from $pG$. For a split mono $u$ in $hJ$, $pG(u)$ is an identity. Thus $u$ is invertible, by the same calculation as in \S3.

On a connected component $X$ of $J^\simeq$, $G$ is equivalent to a constant. We obtain a retraction of the inclusion $X\hookrightarrow J$ from a constant diagram at some $y$. Compose its section with the constant map $y\to x$ given by the projection at one $x\in X$. This gives a transformation to the constant at $x$ which is an equivalence at $x$, hence everywhere by connectedness. It therefore gives a homotopy \emph{in the core} contracting $X$.

\lead{Sufficiency}
Take the wide subcategory of $h\A$ consisting of fresh identities and arrows over noninvertible arrows of $hJ$. It is closed under composition, since an invertible composite forces the first factor to be split monic and hence both factors to be invertible. Pull back along $\A\to N(h\A)$, taking the nerve of this subcategory, to get $\A_0$. This keeps entire components of mapping spaces with all their homotopies.

Collapse $\A_0\to J$ is essentially surjective. Between distinct representatives \eqref{mapping} gives an equivalence on mapping spaces. At each representative the sole change is the replacement of the contractible space $\Aut_J(x)$ by the fresh identity point. Thus collapse is an equivalence. For an inverse $b\colon J\to\A_0$, the natural retraction constructed above gives
\[
 j\simeq jpb\longrightarrow b\longrightarrow jpb\simeq j .
\]
This is the required retraction of diagrams.\hfill$\square$

\medskip
Take $J=K(\mathbb Z,2)$, with $hJ\simeq *$. The test uses just one old object $x^+$. Its endomorphism space is $K(\mathbb Z,1)\amalg\{1_{x^+}\}$ by \eqref{mapping}. The identity is isolated, so every $J$-diagram in $\A$ is constant up to equivalence. The retract $x$ has automorphism space $K(\mathbb Z,1)$, and $j$ records all of it. Thus $x$ is generated by $x^+$, yet $j$ cannot be obtained by splitting any diagram on $x^+$.
\begingroup
\small
\lead{Use of AI}
GPT-6.3 Astra played a substantial role in developing the results, constructing the proofs, reviewing the arguments and preparing the manuscript. The author has read the manuscript in full.

\endgroup
\end{document}